%% file: main.tex
\documentclass[11pt]{article}

\usepackage[numbers]{natbib}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{xcolor}
\usepackage{array}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{hyperref}
\usepackage{algorithm}
\usepackage{algpseudocode}
\usepackage{enumitem}\usepackage[margin=1in]{geometry}

\hypersetup{colorlinks=true,citecolor=blue,linkcolor=blue,hypertexnames=false}
\allowdisplaybreaks

\input{_0_vars}

\input{_1_maths}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{definition}

\begin{document}

\date{November 17, 2026}
\title{\paperTitle}
\author{\paperAuthor}
\maketitle

\begin{abstract}
\input{00_abstract}
\end{abstract}
\newpage
\input{_2_body}

\bibliographystyle{alpha}
\begingroup
\hypersetup{urlcolor=black}
\bibliography{ref}
\endgroup

\section*{Acknowledgements and AI Disclosure}
The authors would like to thank Eleanor M. Song for very helpful discussions.

The first author knew about this conjecture while he was a Ph.D. student at UT-Austin and was taking a quantum class from Scott Aaronson. The authors began working on this problem after hearing that the AA conjecture was being solved. The paper was completed on November 17, 2026. The AI tools used in this paper were GPT 6.0 Astra and Claude 5.1. The major ideas came from the AI tools. The authors also used AI tools to improve the presentation of the paper, including its language and grammar. All of the proofs in this paper, have been carefully rewritten by humans. All of the proofs have been verified by humans and different AI models. The authors take full responsibility for the correctness of the entire paper.

\end{document}

%% file: _0_vars.tex
\newcommand{\paperTitle}{Improved Influence Bounds for Bounded Low-Degree Polynomials}
\newcommand{\paperAuthor}{Zhao Song\thanks{\texttt{magic.linuxkde@gmail.com}. The authors would like to thank Eleanor M. Song for very helfpul discussions.} \and Song Yue}

%% file: _1_maths.tex
\newcommand{\E}{\mathbb E}

\newcommand{\Var}{\mathrm{Var}}

\renewcommand{\d}{\mathrm{d}}

%% file: 00_abstract.tex
Turturean \cite{t26} proved the Aaronson--Ambainis conjecture.
We improve the dependence on the degree in his lower bound for the maximum influence of a bounded polynomial on the uniform Boolean cube.
For every polynomial $f:\{-1,1\}^n\to[-1,1]$ of degree at most $d\ge1$ and variance $V:=\Var[f]$, we prove
$\max_{i\in[n]}\operatorname{Inf}_i(f)\ge c\frac{V^{5/2}}{d^5},
$
where $\operatorname{Inf}_i(f):=\E[(f(x)-f(x^i))^2]/4$ and $x^i$ is obtained from $x$ by flipping coordinate $i$.
For every integer $d\ge1$ and every $0<V<1$, we also construct a symmetric polynomial $f:\{-1,1\}^n\to[-1,1]$ in some dimension $n$ with degree at most $d$, variance $V$, and
$\max_{i\in[n]}\operatorname{Inf}_i(f)\le C\frac{V^2}{d^2}.
$
Here $c,C>0$ are absolute constants.

We conjecture that the right answer for this problem is $\Theta(V^2/d^2)$.

%% file: _2_body.tex
\input{01_intro}

\input{10_preli}
\input{30_upper}
\input{40_lower}

%% file: 01_intro.tex
\section{Introduction}
\label{sec:intro_influence_bounds}

How small can the largest influence of a bounded polynomial be if we fix its degree and variance but allow arbitrarily many variables?
On the uniform Boolean cube, we measure the influence of a variable by one quarter of the expected squared change in the polynomial when we flip that bit.
For example, the average of $n$ independent uniform signs has variance $1/n$ and each coordinate has squared influence $1/n^2$.
Thus even in degree one, the largest influence can be as small as the square of the variance.

Aaronson and Ambainis \cite[Conjecture~1.7]{aa14} proposed a lower bound that depends polynomially on the variance and the reciprocal of the degree.
In our normalization, their conjecture asserts that there are absolute constants $c,C>0$ such that every $f:\{-1,1\}^n\to[-1,1]$ of degree at most $d\ge1$ and variance $V:=\Var[f]$ under the uniform measure satisfies
\[
  \max_{i\in[n]}\operatorname{Inf}_i(f)\ge c(V/d)^C.
\]

The motivation comes from quantum query complexity.
The acceptance probability of a quantum algorithm making $T$ queries to a Boolean input is a polynomial of degree at most $2T$.
Aaronson and Ambainis \cite[Lemma~3.2 and Theorem~3.3]{aa14} showed how to use the conjecture to estimate this probability by a deterministic classical algorithm.
For $0<\epsilon,\delta<1$, the algorithm makes $\operatorname{poly}(T,1/\epsilon,1/\delta)$ queries and achieves additive error at most $\epsilon$ on at least a $1-\delta$ fraction of inputs.
The algorithm queries an influential bit and restricts the polynomial to the observed value.
It can apply the same influence bound after each query because restrictions preserve boundedness and do not increase the degree.
Once the remaining variance is small, the conditional mean gives an accurate estimate on most remaining inputs.

Dinur, Friedgut, Kindler, and O'Donnell \cite[Theorem~7]{dfko07} proved a Fourier tail inequality that yields a lower bound of $V^2\exp(-O(d))$ on the maximum influence.
Turturean \cite[Theorem~1.1]{t26} proved the conjecture by relating influences to fractional certificates, obtaining $\Omega(V^{5/2}/d^6)$.
Kintali \cite{k26} simplified the argument by averaging fractional certificates directly.
Blanc, Docter, Strassle, and Tan \cite{bdst26} explained how a routing lemma on the cube leads to an inequality for pairs of inputs.
Huffstutler, Miloschewsky, and Podder \cite{hmp26} derived a polynomial influence bound through their completion framework for partial Boolean functions.

\subsection{Our Results}
\label{sec:our_results}

Let $Q_n:=\{-1,1\}^n$ carry the uniform probability measure. For $x\in Q_n$, let $x^i$ denote $x$ with coordinate $i$ flipped. We use the variance and squared-influence conventions
\[
 \Var[f]:=\E[(f-\E[f])^2],
 \qquad \operatorname{Inf}_i(f):=\E[(\frac{f(x)-f(x^i)}2)^2].
\]
The degree of a function on $Q_n$ is the degree of its unique multilinear representation.  

\begin{table}[!ht]
\centering 
\begin{tabular}{|l|l|l|l|}
\hline
Year & Author & Reference & Bound \\
\hline
2007 & Dinur, Friedgut, Kindler, and O'Donnell & \cite[Theorem~7]{dfko07} & $M\ge V^2\exp(-O(d))$ \\
2026 & Turturean & \cite{t26} & $M\ge\Omega(V^{5/2}/d^6)$ \\
2026 & Kintali & \cite[Theorem~1]{k26} & $M\ge\Omega(V^4/d^8)$ \\
2026 & Blanc, Docter, Strassle, and Tan & \cite[Theorem~1]{bdst26} & $M\ge\Omega(V^8/d^{12})$ \\
2026 & Huffstutler, Miloschewsky, and Podder & \cite[Theorem~7]{hmp26} & $M\ge\Omega(V^{12}/d^{12})$ \\
2026 & Ivanisvili & \cite[Theorem]{i26} & $M\ge\Omega(V^4/d^8)$ \\
2026 & Sra & \cite[Theorem~2.1]{s26} & $M\ge\Omega(V^3/d^8)$ \\
2026 & Fredriksen & \cite[Theorem~1]{f26} & $M\ge\Omega(V^{5/2}/d^{11/2})$ \\
\hline
2026 & This work & Theorem~\ref{thm:intro_lower_bound} & $M\ge\Omega(V^{5/2}/d^5)$ \\
2026 & This work & Theorem~\ref{thm:intro_upper_bound} & $M\le O(V^2/d^2)$ \\
\hline
\end{tabular}
\caption{Unconditional bounds for maximum squared influence on the uniform cube. Let $V:=\Var[f]$ and $M:=\max_i\operatorname{Inf}_i(f)$. Every lower bound holds for all $f:Q_n\to[-1,1]$ of degree at most $d\ge1$. The last row holds for every $d\ge1$ and every prescribed $0<V\le v_0$ for fixed $v_0<1$, with an implied constant depending only on $v_0$.}
\label{tab:result_history}
\end{table}

We state our first result as follows.
\begin{theorem}[Informal version of Theorem~\ref{thm:lower_stopped_smoothing}]\label{thm:intro_lower_bound}
Let $f:Q_n\to[-1,1]$ have degree at most $d\ge1$ and variance $V:=\Var[f]$ under the uniform measure. Then
\[
 \max_{i\in[n]}\operatorname{Inf}_i(f)\ge\Omega(V^{5/2}/d^5).
\]
\end{theorem}

We state our second result as follows.
\begin{theorem}[Informal version of Theorem~\ref{thm:upper_extremal_family}]\label{thm:intro_upper_bound}
Fix $0<v_0<1$. There is a constant $C_{v_0}>0$, depending only on $v_0$, such that for every integer $d\ge1$ and every $0<V\le v_0$, there exist an integer $n\ge1$ and a permutation-invariant polynomial $f:Q_n\to[-1,1]$ of degree at most $d$ satisfying
\[
  \Var[f]=V,\qquad \max_{i\in[n]}\operatorname{Inf}_i(f)\le C_{v_0}\frac{V^2}{d^2}.
\]
\end{theorem}
We conjecture that the right answer for this problem is $\Theta(V^2/d^2)$.

{\bf Organization of this paper.} Section~\ref{sec:preliminary_results} introduces the Chebyshev polynomials, fractional certificates, and noise operators used in the proofs.
In Section~\ref{sec:upper_bound}, we prove Theorem~\ref{thm:intro_upper_bound} by constructing symmetric polynomials with prescribed variance and small maximum influence.
In Section~\ref{sec:lower_bound}, we combine fractional certificates with coordinatewise smoothing to prove Theorem~\ref{thm:intro_lower_bound} and its extension to arbitrary product measures.

%% file: 10_preli.tex
\section{Preliminaries}
\label{sec:preliminary_results}

For a finite index set $I$, let $Q_I:=\{-1,1\}^I$. Set $Q_n:=Q_{[n]}$. For $S\subseteq[n]$, let $x^S$ denote $x$ with the signs in $S$ reversed. Set $\Delta(x,y):=\{i:x_i\ne y_i\}$ and $\bar x:=-x$.

\subsection{Symmetric polynomials on the cube}
\label{sec:symmetric_polynomials}

\begin{definition}[Chebyshev polynomials, {\cite[Section~2]{fhkl16}}]\label{def:chebyshev_polynomial}
For each integer $k\ge0$, let $T_k$ be the degree-$k$ polynomial determined by $T_k(\cos\theta):=\cos(k\theta)$ for all real $\theta$.
\end{definition}

\begin{lemma}[Bernstein--Markov inequality, {\cite[Proposition~3.1]{fhkl16}}]\label{lem:bernstein_markov}
If $p$ has degree at most $k$ and $|p|\le1$ on $[-1,1]$, then $|p'(t)|\le k/\sqrt{1-t^2}$ for $|t|<1$.
\end{lemma}

\begin{lemma}\label{lem:upper_chebyshev}
For odd $k\ge1$ and $|t|\le1$, we have $T_k(t)=(-1)^{(k-1)/2}\sin(k\arcsin t)$.
\end{lemma}
\begin{proof}
Let $a:=\arcsin t$ and $m:=(k-1)/2$. Since $a\in[-\pi/2,\pi/2]$, we have $t=\cos(\pi/2-a)$.
We have
\[
 T_k(t)=\cos(k\pi/2-ka)
 =\cos(k\pi/2)\cos(ka)+\sin(k\pi/2)\sin(ka)
 =(-1)^m\sin(ka).
\]
The first step follows from Definition~\ref{def:chebyshev_polynomial} with $\theta:=\pi/2-a$.
The second step follows from the cosine subtraction formula.
The last step follows from $k\pi/2=m\pi+\pi/2$, so the cosine vanishes and the sine equals $(-1)^m$.
\end{proof}

\begin{definition}[Symmetric Chebyshev family]\label{def:symmetric_chebyshev}
For integers $k,n\ge1$, let $H_{k,n}(x):=T_k((x_1+\cdots+x_n)/n)$ on $Q_n$. Filmus, Hatami, Keller, and Lifshitz~\cite[Section~3.1, after Theorem~3.3]{fhkl16} and Turturean~\cite[Section~9.4]{t26} use this family to study sensitivity and row costs, respectively.
\end{definition}

\begin{lemma}\label{lem:chebyshev_family}
For odd $k$, the function $H_{k,n}$ in Definition~\ref{def:symmetric_chebyshev} has degree at most $k$, takes values in $[-1,1]$, and has mean zero under the uniform measure.
\end{lemma}
\begin{proof}
By Definition~\ref{def:chebyshev_polynomial}, $T_k$ is bounded by one on $[-1,1]$. Substitution of a linear form followed by multilinearization preserves the degree upper bound. Lemma~\ref{lem:upper_chebyshev} gives $H_{k,n}(-x)=-H_{k,n}(x)$, so the mean vanishes.
\end{proof}

\begin{lemma}[Majority, {\cite[Section~9.3]{t26}}]\label{lem:majority_influence}
For odd $N\ge1$, let $G(x):=\operatorname{sign}(\sum_{i=1}^N x_i)$ on $Q_N$. Under the uniform measure, $\Var[G]=1$ and $\operatorname{Inf}_i(G)\le1/\sqrt N$ for every $i$.
\end{lemma}

\subsection{Fractional packings and certificates}
\label{sec:lower_row_costs}

For $a\in[0,\infty)^n$ and $S\subseteq[n]$, let $a(S):=\sum_{i\in S}a_i$ and $|a|_1:=a([n])$.

\begin{definition}[Row, {\cite[Definition~2.3]{t26}}]\label{def:certificate_row}
A row of $h:Q_n\to\mathbb R$ at $x$ is a vector $a^x\in[0,\infty)^n$ satisfying $|h(x)-h(x^S)|\le a^x(S)$ for every $S\subseteq[n]$. Its cost is $|a^x|_1$. For $h$ taking values in $\{0,1\}$, a row is a fractional certificate.
\end{definition}

\begin{definition}[Fractional packing, {\cite[Section~3.1]{ab26}, \cite[Section~6.5]{t26}}]\label{def:fractional_packing}
A fractional packing on $[n]$ consists of weights $\kappa_S\ge0$ for $S\subseteq[n]$ such that $\sum_{S\ni i}\kappa_S\le1$ for every $i\in[n]$.
\end{definition}

\begin{lemma}[Fractional block sensitivity, {\cite[Theorem~3.3]{ab26}}]\label{lem:fractional_block_sensitivity}
For $f:Q_n\to[-1,1]$ of degree at most $d$, every $x$ and every packing in Definition~\ref{def:fractional_packing} satisfy $\sum_S\kappa_S|f(x)-f(x^S)|/2\le\pi^2d^2/4$.
\end{lemma}

\begin{lemma}[Packing bound, {\cite[Lemma~6.5 and Remark~6.9]{t26}}]\label{lem:fractional_packing}
If $f:Q_n\to[-1,1]$ has degree at most $d$, then $\sum_S\kappa_S|f(x)-f(x^S)|\le\pi^2d^2$ for all $x$ and packings $\kappa$.
\end{lemma}
\begin{proof}
Fix $x$ and a packing $\kappa$ as in Definition~\ref{def:fractional_packing}. Set $t_S:=|f(x)-f(x^S)|$. Agarwal and Ben-David~\cite[Section~3.1]{ab26} measure the change on $S$ by $t_S/2$.
We have
\[
 \sum_S\kappa_S t_S
 =2\sum_S\kappa_S\frac{t_S}{2}
 \le 2\cdot\frac{\pi^2d^2}{4}
 =\frac{\pi^2d^2}{2}
 \le\pi^2d^2.
\]
The first step follows from $t_S=2(t_S/2)$ for each block $S$.
The second step follows from Lemma~\ref{lem:fractional_block_sensitivity}.
The third step follows from simple algebra.
The last step follows from $\pi^2d^2\ge0$.
\end{proof}

\begin{lemma}[Packing duality, {\cite[Proposition~6.7]{t26}}]\label{lem:packing_duality}
If real $t_S$ satisfy $\sum_S\kappa_S t_S\le K$ for every fractional packing $\kappa$, then some $a\in[0,\infty)^n$ satisfies $|a|_1\le K$ and $a(S)\ge t_S$ for every $S\subseteq[n]$.
\end{lemma}

\begin{lemma}[Row bound, {\cite[Theorem~6.8]{t26}}]\label{lem:lower_degree_rows}
Every $f:Q_n\to[-1,1]$ of degree at most $d$ has a row of cost at most $\pi^2d^2$ at each point.
\end{lemma}
\begin{proof}
Fix $x$ and set $t_S:=|f(x)-f(x^S)|$. Lemma~\ref{lem:fractional_packing} verifies the hypothesis of Lemma~\ref{lem:packing_duality} with $K:=\pi^2d^2$. By Definition~\ref{def:certificate_row}, the resulting vector is a row at $x$ of cost at most $K$.
\end{proof}

\subsection{Matching and antipodal pairs}
\label{sec:lower_determinant_matching}

Throughout this subsection let $g:Q_n\to\{0,1\}$, $O:=g^{-1}(1)$, and $b_j:=|\{x\in O:x^j\notin O\}|$. Thus $b_j$ counts the boundary edges in direction $j$.

\begin{definition}[Wing, {\cite[Definition~2.2]{t26}}]\label{def:boolean_wing}
A wing at $x\in O$ is a set $A_x\subseteq[n]$ such that $x^S\in O$ for all $S\subseteq A_x$.
\end{definition}

\begin{lemma}[Matching, {\cite[Theorem~3.1]{t26}}]\label{lem:lower_matching}
For any choice of wings $A_x$ at $x\in O$, there is a permutation $\tau$ of $O$ with $\tau(x)_i\ne x_i$ for $i\in A_x$ and $|\{x\in O:\tau(x)_j=x_j\}|\le b_j$ for every $j$.
\end{lemma}

\begin{lemma}[Overlap, {\cite[Lemma~6.2]{kt16}, \cite[Lemma~4.1]{t26}}]\label{lem:certificate_overlap}
If $g(x)\ne g(y)$ and $\lambda^x,\lambda^y$ are rows of $g$ at $x,y$, then $\sum_{i\in\Delta(x,y)}\min\{\lambda_i^x,\lambda_i^y\}\ge1$.
\end{lemma}

\begin{definition}[Weighted overlap, {\cite[Eq.~(7.1)]{t26}}]\label{def:weighted_overlap}
For rows $a^x$ of $h:Q_n\to\mathbb R$ and $w\in(0,\infty)^n$, let $s_{xy}(w):=\sum_{i\in\Delta(x,y)}w_i a_i^x a_i^y$.
\end{definition}

\begin{lemma}[Antipodal inequality, {\cite[Theorem~4.3]{t26}}]\label{lem:antipodal_pairs}
For rows $\lambda^x$ of $g$ and $w\in(0,\infty)^n$, the overlaps in Definition~\ref{def:weighted_overlap} satisfy $\sum_{u\in O:\bar u\notin O}1/s_{u,\bar u}(w)\le\sum_j b_j/w_j$.
\end{lemma}
\begin{proof}
Let $Z:=\{u\in O:\bar u\notin O\}$ and $\ell_j:=1/w_j$. For $u\in Z$, Lemma~\ref{lem:certificate_overlap} gives a coordinate with both row entries positive. Since $w_j>0$, the overlap $s_{u,\bar u}(w)$ is positive. Set $\omega_u:=1/s_{u,\bar u}(w)$ and $A_u:=\{j:\omega_u\lambda_j^{\bar u}>\ell_j\}$.
We have
\[
 \sum_j\lambda_j^u\frac{\omega_u\lambda_j^{\bar u}}{\ell_j}
 =\omega_u\sum_j w_j\lambda_j^u\lambda_j^{\bar u}
 =\omega_u s_{u,\bar u}(w)=1.
\]
The first step follows from $\ell_j=1/w_j$.
The second step follows from Definition~\ref{def:weighted_overlap} since $\Delta(u,\bar u)=[n]$.
The last step follows from the choice of $\omega_u$.

On $A_u$ the multiplier of $\lambda_j^u$ in the sum is strictly greater than one. If $\lambda^u(A_u)>0$, at least one positive term strictly increases, so the sum over $A_u$ exceeds $\lambda^u(A_u)$. All other terms are nonnegative. Thus $\lambda^u(A_u)<1$, which also holds if the mass is zero. By Definition~\ref{def:certificate_row}, changing $g(u)$ requires flipping a set of mass at least one. Hence $A_u$ is a wing as in Definition~\ref{def:boolean_wing}.

Take empty wings on $O\setminus Z$ and choose $\tau$ by Lemma~\ref{lem:lower_matching}. For $u\in Z$ let $G_u:=\{j:\tau(u)_j=u_j\}$. The matching flips every coordinate in $A_u$, so $G_u\cap A_u=\emptyset$. Flipping $G_u$ in $\bar u$ produces $\tau(u)\in O$. Since $\bar u\notin O$, its row satisfies $\lambda^{\bar u}(G_u)\ge1$. Let $N_j:=|\{u\in Z:j\in G_u\}|$.
We have
\[
 \sum_{u\in Z}\omega_u
 \le\sum_{u\in Z}\omega_u\lambda^{\bar u}(G_u)
 \le\sum_{u\in Z}\ell(G_u)
 =\sum_j\ell_j N_j
 \le\sum_j\ell_j b_j
 =\sum_j b_j/w_j.
\]
The first step follows from $\lambda^{\bar u}(G_u)\ge1$ and $\omega_u>0$.
The second step follows from $\omega_u\lambda_j^{\bar u}\le\ell_j$ for every $j\in G_u$.
The third step follows from counting the occurrences of each $\ell_j$ in the finite sum.
The fourth step follows from Lemma~\ref{lem:lower_matching}, which bounds the agreements on all of $O$ by $b_j$, hence also $N_j\le b_j$.
The last step follows from $\ell_j=1/w_j$.
\end{proof}

\begin{definition}[Subcube, {\cite[Section~5.1]{t26}}]\label{def:free_coordinates}
For $F\subseteq[n]$ and $z\in Q_{[n]\setminus F}$, let $C(F,z):=\{x\in Q_n:x_{[n]\setminus F}=z\}$. For $i\in F$, let $b_i(F,z)$ count the boundary edges of $g$ in direction $i$ inside $C(F,z)$.
\end{definition}

\begin{lemma}[Subcube inequality, {\cite[proof of Proposition~5.2]{t26}}]\label{lem:subcube_pairs}
For rows $\lambda^x$ of $g$, $w>0$ and $C:=C(F,z)$, $\sum_{x\in C:g(x)=1,g(x^F)=0}1/s_{x,x^F}(w)\le\sum_{i\in F}b_i(F,z)/w_i$.
\end{lemma}
\begin{proof}
In the subcube of Definition~\ref{def:free_coordinates}, flipping any subset of $F$ leaves the fixed coordinates unchanged. Thus the restriction of $\lambda^x$ to $F$ is a row by Definition~\ref{def:certificate_row}. The antipode of $x$ in $C$ is $x^F$. Since $\Delta(x,x^F)=F$, restricting the rows leaves the overlap unchanged. Lemma~\ref{lem:antipodal_pairs} on $C$ gives the claim.
\end{proof}

\subsection{Level sets and coordinate weights}
\label{sec:levels_and_weights}

\begin{definition}[Threshold function, {\cite[Section~7]{t26}}]\label{def:threshold_function}
For $h:Q_n\to\mathbb R$ and $t\in\mathbb R$, let $g_t(x):=\mathbf1_{\{h(x)>t\}}$. For $v\in\mathbb R$, set $v_+:=\max\{v,0\}$.
\end{definition}

\begin{lemma}[Threshold rows, {\cite[Lemma~2.4(iii)]{t26}}]\label{lem:threshold_rows}
If $a^x$ is a row of $h$ at $x$ and $h(x)\ne t$, then $a^x/|h(x)-t|$ is a row at $x$ of $g_t$ from Definition~\ref{def:threshold_function}.
\end{lemma}

\begin{lemma}[Threshold overlap, {\cite[Lemma~7.1]{t26}}]\label{lem:threshold_overlap}
If $h(y)<t<h(x)$ and $w>0$, the rows in Lemma~\ref{lem:threshold_rows} have overlap $s_{xy}(w)/((h(x)-t)(t-h(y)))>0$, with $s_{xy}$ from the rows of $h$.
\end{lemma}

\begin{lemma}[Level integrals, {\cite[Lemma~7.3(i)--(ii)]{t26}}]\label{lem:level_integrals}
For $u,v\in\mathbb R$, $\int_{\mathbb R}(u-t)_+(t-v)_+\,\d t=(u-v)_+^3/6$ and $\int_{\mathbb R}|\mathbf1_{\{u>t\}}-\mathbf1_{\{v>t\}}|\,\d t=|u-v|$.
\end{lemma}

\begin{proof}
The first integrand vanishes unless $v<t<u$, so the first integral is zero for $u\le v$. For $u>v$ set $s:=(t-v)/(u-v)$.
We have
\[
 \int_{\mathbb R}(u-t)_+(t-v)_+\,\d t
 =\int_v^u (u-t)(t-v)\,\d t
 =(u-v)^3\int_0^1s(1-s)\,\d s
 =\frac{(u-v)^3}{6}.
\]
The first step follows from the support of the integrand.
The second step follows from the substitution $t=v+(u-v)s$. The two factors become $(u-v)(1-s)$ and $(u-v)s$, and $\d t=(u-v)\,\d s$ supplies the third power.
The last step follows from evaluating $s^2/2-s^3/3$ at $1$ and $0$.

The two indicators in the second integral differ precisely on $[\min\{u,v\},\max\{u,v\})$. Their absolute difference integrates to the length $|u-v|$ of this interval.
\end{proof}

\begin{definition}[Weighted sums over pairs]\label{def:pair_weights}
Let $A,B$ be nonempty finite sets. For $x\in A$ and $y\in B$, take nonnegative vectors $\lambda^x,\nu^y\in\mathbb R^n$ and sets $J(x,y)\subseteq[n]$. For $w\in(0,\infty)^n$, let $D_{xy}(w):=\sum_{i\in J(x,y)}w_i\lambda_i^x\nu_i^y$.
\end{definition}

\begin{lemma}[Removing weights, {\cite[Lemma~5.3]{t26}}]\label{lem:remove_weights}
In Definition~\ref{def:pair_weights}, if all $D_{xy}(w)>0$ and $\sum_{x,y}1/D_{xy}(w)\le C\sum_i1/w_i$ for every $w>0$, then $(\sum_x1/|\lambda^x|_1)(\sum_y1/|\nu^y|_1)\le C$.
\end{lemma}

\subsection{Product measures and smoothing}
\label{sec:product_noise}

\begin{definition}[Product measure]\label{def:product_measure}
Let $\mu:=\prod_{i=1}^n\mu_i$ on $Q_n$ and $X\sim\mu$. Set $p_i:=\mu_i(1)$, $q_i:=1-p_i$, $m_i:=2p_i-1$, and $\sigma_i:=2\sqrt{p_iq_i}$. Let $\mu_{-i}:=\prod_{j\ne i}\mu_j$.
\end{definition}

\begin{definition}[Coordinate increments]\label{def:product_increments}
For $h:Q_n\to\mathbb R$ and $\mu$ as in Definition~\ref{def:product_measure}, let $\Delta_i h:=h(X_{-i},1)-h(X_{-i},-1)$, with the sign inserted at $i$. Define the squared influence $I_i^\mu(h):=p_iq_i\E_{\mu_{-i}}[(\Delta_i h)^2]$ and the mean absolute increment $L_i^\mu(h):=4p_iq_i\E_{\mu_{-i}}[|\Delta_i h|]$.
\end{definition}

\begin{definition}[Coordinatewise noise, cf. {\cite[Section~2]{fhkl16}}]\label{def:coordinate_noise}
For $r\in[0,1]^n$, let $(T_r h)(x):=\E[h(Y)]$, where independently for each $i$ we set $Y_i:=x_i$ with probability $r_i$ and otherwise draw $Y_i$ from $\mu_i$.
\end{definition}

\begin{lemma}[Integrated influence, cf. {\cite[proof of Proposition~7.4]{t26}}]\label{lem:integrated_influence}
For every product measure $\mu$ and $h:Q_n\to\mathbb R$, $\int_{\mathbb R} I_i^\mu(g_t)\,\d t=L_i^\mu(h)/4$ for each $i$.
\end{lemma}
\begin{proof}
Fix $i$. At each value of $X_{-i}$ the increment $\Delta_i g_t$ belongs to $\{-1,0,1\}$. In particular, $(\Delta_i g_t)^2=|\Delta_i g_t|$.
We have
\[
 \begin{aligned}
 \int_{\mathbb R} I_i^\mu(g_t)\,\d t
 &=p_iq_i\int_{\mathbb R}\E_{\mu_{-i}}[(\Delta_i g_t)^2]\,\d t
 =p_iq_i\int_{\mathbb R}\E_{\mu_{-i}}|\Delta_i g_t|\,\d t\\
 &=p_iq_i\E_{\mu_{-i}}\int_{\mathbb R}|\Delta_i g_t|\,\d t
 =p_iq_i\E_{\mu_{-i}}|\Delta_i h|
 =L_i^\mu(h)/4.
 \end{aligned}
\]
The first step follows from the formula for $I_i^\mu$ in Definition~\ref{def:product_increments}.
The second step follows from the three possible values of $\Delta_i g_t$.
The third step follows from linearity of the integral since the expectation is a finite sum.
The fourth step follows from Lemma~\ref{lem:level_integrals} applied to the two values of $h$ at the endpoints of each edge.
The last step follows from the factor $4p_iq_i$ in the definition of $L_i^\mu$ in Definition~\ref{def:product_increments}.
\end{proof}

\begin{lemma}[Multilinear extension, {\cite[Lemma~6.2]{t26}}]\label{lem:multilinear_extension}
If $f:Q_n\to[-1,1]$, its multilinear extension $F$ satisfies $|F(z)|\le1$ on $[-1,1]^n$.
\end{lemma}

Let $F$ be the multilinear extension of $f:Q_n\to[-1,1]$. For $x\in Q_n$ and the retention probabilities $r$ in Definition~\ref{def:coordinate_noise}, set $z_i:=m_i+r_i(x_i-m_i)$. Let $\Delta_i h(x_{-i})$ denote the increment in Definition~\ref{def:product_increments} evaluated at $x_{-i}$.

\begin{lemma}[Noise and derivatives, cf. {\cite[proofs of Theorem~5.1 and Lemma~5.2]{fhkl16}}]\label{lem:noise_derivative}
We have $(T_r f)(x)=F(z)$ and $\Delta_i(T_r f)(x_{-i})=2r_i\partial_iF(z)$ for each $i$.
\end{lemma}
\begin{proof}
The independent signs $Y_i$ in Definition~\ref{def:coordinate_noise} have means $r_ix_i+(1-r_i)m_i=z_i$. For uniform signs and a common retention probability $\alpha$, this gives $z=\alpha x$. For any $S\subseteq[n]$, independence gives $\E[\prod_{j\in S}Y_j]=\prod_{j\in S}z_j$. Applying this to each monomial of $F$ gives $(T_r f)(x)=\E[F(Y)]=F(z)$.

Fix $x_{-i}$. Set $z_i^\pm:=(1-r_i)m_i\pm r_i$. Multilinearity gives $F(z)=A+z_i B$, where $A:=F(z_1,\ldots,z_{i-1},0,z_{i+1},\ldots,z_n)$ and $B:=\partial_iF(z)$ depend only on $z_{-i}$.
We have
\[
 \Delta_i(T_r f)(x_{-i})
 =(A+z_i^+B)-(A+z_i^-B)
 =(z_i^+-z_i^-)B
 =2r_i B
 =2r_i\partial_iF(z).
\]
The first step follows from evaluating $F$ at the two endpoints in coordinate $i$.
The second step follows from simple algebra.
The third step follows from $z_i^+-z_i^-=2r_i$.
The last step follows from the formula for the slope $B$.
\end{proof}

\begin{lemma}[Weighted derivative estimate]\label{lem:lower_weighted_gradient}
If $F$ has total degree at most $d\ge1$ and $|F|\le1$ on $[-1,1]^n$, then $\sum_i\sqrt{1-z_i^2}|\partial_iF(z)|\le ed$ for every $z\in[-1,1]^n$.
\end{lemma}
\begin{proof}
We may take $d$ to be an integer, since replacing a real degree bound by its floor only strengthens the conclusion. Choose $s_i\in\{-1,1\}$ with $s_i\partial_iF(z)=|\partial_iF(z)|$. Let $y_i(t):=z_i\cos t+s_i\sqrt{1-z_i^2}\sin t$ and $q(t):=F(y(t))$. For real $t$, the vectors $(z_i,s_i\sqrt{1-z_i^2})$ and $(\cos t,\sin t)$ both have Euclidean norm one. Their inner product lies in $[-1,1]$ by Cauchy--Schwarz, so $|q(t)|\le1$. Each $y_i$ is a linear combination of $e^{it}$ and $e^{-it}$. Thus a monomial of degree at most $d$ gives only frequencies between $-d$ and $d$.
We have
\[
 q'(0)=\sum_i\partial_iF(z)y_i'(0)
 =\sum_i\partial_iF(z)s_i\sqrt{1-z_i^2}
 =\sum_i\sqrt{1-z_i^2}|\partial_iF(z)|.
\]
The first step follows from the chain rule at $y(0)=z$.
The second step follows from differentiating $y_i(t)$ at zero.
The last step follows from the choice of $s_i$.

Expand $q(t)=\sum_{k=-d}^d b_k e^{ikt}$ and set $P(u):=\sum_{k=-d}^d b_k u^{k+d}$. On the unit circle, $|P(e^{it})|=|q(t)|\le1$. The maximum modulus principle gives $|P(u)|\le1$ on $|u|\le1$. Since $\deg P\le2d$, the function $R(u):=u^{2d}P(1/u)$ extends to a polynomial at zero. It also has modulus at most one on the unit circle, hence throughout the disk. Applying this bound at $1/u$ gives $|P(u)|\le|u|^{2d}$ for $|u|\ge1$.

For real $t,v$ set $u:=e^{i(t+iv)}$, so $|u|=e^{-v}$. The two bounds on $P$ give $|P(u)|\le e^{2d\max\{-v,0\}}$.
We have
\[
 |q(t+iv)|=|u^{-d}P(u)|=e^{dv}|P(u)|
 \le e^{dv+2d\max\{-v,0\}}=e^{d|v|}.
\]
The first step follows from the definition of $P$.
The second step follows from $|u|=e^{-v}$.
The third step follows from the bound on $P(u)$.
The last step follows from $v+2\max\{-v,0\}=|v|$, by considering the two signs of $v$.

The finite exponential sum $q$ is entire. On the circle $|t+iv|=1/d$ we have $|v|\le1/d$, so $|q|\le e$. Cauchy's derivative estimate bounds $|q'(0)|$ by the maximum modulus on this circle divided by its radius, giving $|q'(0)|\le ed$. The formula for $q'(0)$ proves the claimed bound.
\end{proof}

%% file: 30_upper.tex
\section{An extremal upper bound}
\label{sec:upper_bound}

\subsection{The upper bound at prescribed variance}
\label{sec:upper_prescribed_variance}
\begin{theorem}\label{thm:upper_extremal_family}
There is an absolute constant $C>0$ such that, for every integer $d\ge1$ and every $0<v\le1$, there exist $n\ge1$ and a permutation-invariant $f:Q_n\to[-1,1]$ of degree at most $d$ satisfying
\[
 \Var[f]=v,\qquad
 \max_i\operatorname{Inf}_i(f)\le C\frac{v^2}{\sqrt d+d^2(1-v)^3}.
\]
In particular, for every fixed $0<v_0<1$ and $0<v\le v_0$, the upper bound is at most $C v^2/(d^2(1-v_0)^3)$.
\end{theorem}
\begin{proof}
Let $v_*:=1/8192$, $\delta:=1-v$, and $D:=\sqrt d+d^2\delta^3$. We allow $C$ to increase by absolute factors. Since $\sqrt d\le d^2$ and $\delta\le1$, we have $D\le2d^2$. For $v\le v_*$, Lemma~\ref{lem:upper_symmetric} therefore suffices, as $1/d^2\le2/D$. Suppose henceforth that $v>v_*$. In this range a bound $C/D$ implies the desired bound with constant $C/v_*^2$.

Choose an absolute $K\ge1$ as specified below. First suppose that $\delta\le K/\sqrt d$. Let $N$ be the largest odd integer at most $d$ and let $G$ be majority on $N$ signs. The function $f:=\sqrt v\,G$ is symmetric, takes values in $[-1,1]$, and has degree at most $N$. Lemma~\ref{lem:majority_influence} gives $\Var[f]=v$. We have $N\ge d/2$, since $N=d$ for odd $d$ and $N=d-1$ for even $d\ge2$. Cubing $\delta\le K/\sqrt d$ and multiplying by $d^2$ gives $d^2\delta^3\le K^3\sqrt d$, so $D\le(1+K^3)\sqrt d$.
We have
\[
 \operatorname{Inf}_i(f)
 =v\operatorname{Inf}_i(G)
 \le\frac{v}{\sqrt N}
 \le\frac1{\sqrt N}
 \le\frac{\sqrt2}{\sqrt d}
 \le\frac{\sqrt2(1+K^3)}{D}.
\]
The first step follows from squaring the factor $\sqrt v$ in each half-increment.
The second step follows from Lemma~\ref{lem:majority_influence}.
The third step follows from $v\le1$.
The fourth step follows from $N\ge d/2$.
The last step follows from the upper bound on $D$ in this case.

Now suppose that $\delta>K/\sqrt d$. Choose the largest odd $k$ such that $4(k-1)+1\le d$. The next odd integer fails this condition, so $d<4k+5\le9k$. Let $B$ be the constant in Lemma~\ref{lem:upper_kernel} and let $C_b:=\sqrt2(1+2/(b-1))$ as in Lemma~\ref{lem:upper_sign_average}. Choose $0<a\le1$ with $2BC_3\sqrt a\le1$, then take $K$ large enough that $aK^2\ge18$. Set $t:=a\delta^2 k^2$ and $n:=\lfloor t\rfloor$. Since $\delta^2>K^2/d$, we have $t>18k^2/d>2k$. Thus $n\ge2k$ and $n\ge t/2$.

Let $S_n:=\sum_{j=1}^n x_j$ and $G:=P_k(S_n/n)$, with $P_k$ from Definition~\ref{def:upper_integrated_polynomial}. The sum is invariant under permutations, and Lemma~\ref{lem:upper_kernel} gives $|G|\le1$. Multilinearization cannot increase its degree, which is at most $4(k-1)+1\le d$. Since $P_k$ is odd and $S_n$ has a symmetric law, $\E[G]=0$.
We have
\[
 \begin{aligned}
 1-\Var[G]
 &=\E[1-G^2]\le2\E[1-|G|]
 \le2B\E[(1+k|S_n|/n)^{-3}]\\
 &\le2BC_3\frac{\sqrt n}{k}
 \le2BC_3\sqrt a\,\delta\le\delta.
 \end{aligned}
\]
The first step follows from $\E[G]=0$.
The second step follows from $1-G^2=(1-|G|)(1+|G|)$ with $1+|G|\le2$.
The third step follows from the tail bound in Lemma~\ref{lem:upper_kernel}.
The fourth step follows from Lemma~\ref{lem:upper_sign_average} with $N:=n$ and $b:=3$.
The fifth step follows from $n\le a\delta^2k^2$.
The last step follows from the choice of $a$.

Fix $i$ and let $R:=\sum_{j\ne i}x_j$. The absolute half-increment of $G$ equals $|P_k'(u)|/n$ for some $u$ between $(R-1)/n$ and $(R+1)/n$, by the mean value theorem. Since $|u-R/n|\le1/n$ and $k\le n$, we have $1+k|R|/n\le2(1+k|u|)$. The derivative bound in Lemma~\ref{lem:upper_kernel} therefore bounds this half-increment by $16B(k/n)(1+k|R|/n)^{-4}$. Set $B_1:=(16B)^2$.
We have
\[
 \begin{aligned}
 \operatorname{Inf}_i(G)
 &\le B_1\frac{k^2}{n^2}\E[(1+k|R|/n)^{-8}]
 \le B_1 C_8\frac{k^2}{n^2}\frac{\sqrt n}{k}
 =B_1 C_8\frac{k}{n^{3/2}}\\
 &\le B_1 C_8\frac{k}{(a\delta^2 k^2/2)^{3/2}}
 =\frac{B_1 C_8(2/a)^{3/2}}{\delta^3 k^2}
 \le\frac{81B_1 C_8(2/a)^{3/2}}{d^2\delta^3}.
 \end{aligned}
\]
The first step follows from squaring the half-increment bound and averaging.
The second step follows from Lemma~\ref{lem:upper_sign_average} with $N:=n-1$ and $b:=8$.
The third step follows from simple algebra.
The fourth step follows from $n\ge a\delta^2 k^2/2$.
The fifth step follows from simple algebra.
The last step follows from $k>d/9$.

Since $\Var[G]\ge1-\delta=v$, the function $f:=\sqrt{v/\Var[G]}\,G$ has variance $v$ and is bounded by one. This rescaling multiplies all influences by $v/\Var[G]\le1$. In this case $d^2\delta^3>K^3\sqrt d$, so $D\le(1+K^{-3})d^2\delta^3$. Thus the last estimate gives the required bound after increasing $C$. Finally, $v\le v_0$ implies $D\ge d^2(1-v_0)^3$, which gives Theorem~\ref{thm:intro_upper_bound} with $C_{v_0}:=C/(1-v_0)^3$.
\end{proof}

\subsection{Symmetric Chebyshev polynomials}
\label{sec:upper_symmetric_chebyshev}

\begin{lemma}\label{lem:upper_symmetric}
For $d\ge1$ and $0<v\le1/8192$, some rescaled $H_{k,n}$ with $k\le d$ has variance $v$ and maximum influence at most $Cv^2/d^2$ for an absolute $C$.
\end{lemma}
\begin{proof}
For odd $k\ge1$ and $n\ge64k^2$, consider $H_{k,n}$ from Definition~\ref{def:symmetric_chebyshev}. By Lemma~\ref{lem:chebyshev_family}, this function has degree at most $k$, is bounded by one, and has mean zero.
We claim that
\begin{equation}\label{eq:upper_symmetric_estimates}
 \Var[H_{k,n}]\ge\frac{k^2}{128n},
 \qquad\max_i\operatorname{Inf}_i(H_{k,n})\le\frac{247k^2}{n^2}.
\end{equation}
Let $S:=\sum_{i=1}^n X_i$ for independent uniform signs $X_i$. In an expansion of $S^m$, a monomial has expectation zero if any index occurs an odd number of times, and one otherwise.
We have
\[
 \E[S^2]=n,\qquad
 \E[S^4]=n+6\binom n2=3n^2-2n\le3n^2.
\]
In the first equation, only the $n$ squares $X_i^2$ contribute.
In the second equation, the first step follows from counting $n$ fourth powers and $\binom n2$ pairs of distinct indices, each with $\binom42=6$ orders.
The second step follows from $\binom n2=n(n-1)/2$.
The last step follows from $2n\ge0$.

Let $A:=\{S^2\ge n/4\}$.
We have
\[
 \begin{aligned}
 n&=\E[S^2]=\E[S^2\mathbf1_{A^c}]+\E[S^2\mathbf1_A]
 \le n/4+\E[S^2\mathbf1_A]\\
 &\le n/4+\sqrt{\E[S^4]\Pr[A]}
 \le n/4+\sqrt{3n^2\Pr[A]}.
 \end{aligned}
\]
The first step follows from the second moment of $S$.
The second step follows from partitioning the sample space into $A$ and $A^c$.
The third step follows from $S^2<n/4$ on $A^c$.
The fourth step follows from Cauchy--Schwarz applied to $S^2$ and $\mathbf1_A$, whose second moment is $\Pr[A]$.
The last step follows from the fourth moment bound.

Subtracting $n/4$ and squaring gives $9n^2/16\le3n^2\Pr[A]$, so $\Pr[A]\ge3/16$. Markov's inequality gives $\Pr[S^2>16n]\le\E[S^2]/(16n)=1/16$. Let $E:=\{1/2\le |S|/\sqrt n\le4\}$.
We have
\begin{equation}\label{eq:upper_moderate_sum}
 \Pr[E]=\Pr[A]-\Pr[S^2>16n]\ge3/16-\Pr[S^2>16n]\ge3/16-1/16=1/8.
\end{equation}
The first step follows from removing the event $\{S^2>16n\}$ from $A$.
The second step follows from $\Pr[A]\ge3/16$.
The third step follows from $\Pr[S^2>16n]\le1/16$, since the tail probability is subtracted.
The last step follows from simple algebra.

On $E$, let $u:=|S|/n$.
We have
\[
 \frac1{2\sqrt n}\le u\le\frac4{\sqrt n}\le\frac1{2k},
 \qquad 0\le k\arcsin u\le2ku\le1.
\]
In the first chain, the first step follows from $|S|\ge\sqrt n/2$ on $E$. The second step follows from $|S|\le4\sqrt n$ on $E$. The last step follows from $\sqrt n\ge8k$.
In the second chain, the first step follows from $u\ge0$. The second step follows by integrating $(1-t^2)^{-1/2}\le2$ from $0$ to $u\le1/2$. The last step follows from $u\le1/(2k)$.

On the same event, the sine is nonnegative at $k\arcsin u$.
We have
\[
 |H_{k,n}|=\sin(k\arcsin u)\ge\frac{k\arcsin u}{2}
 \ge\frac{ku}{2}\ge\frac{k}{4\sqrt n}.
\]
The first step follows from the odd Chebyshev identity in Lemma~\ref{lem:upper_chebyshev}.
The second step follows from $\sin t\ge t/2$ on $[0,1]$.
The third step follows from $\arcsin u\ge u$.
The last step follows from the lower endpoint of $E$.

We have
\[
 \Var[H_{k,n}]=\E[H_{k,n}^2]\ge\E[H_{k,n}^2\mathbf1_E]
 \ge\frac{k^2}{16n}\Pr[E]\ge\frac{k^2}{128n}.
\]
The first step follows from the zero mean in Lemma~\ref{lem:chebyshev_family}.
The second step follows from nonnegativity of the square.
The third step follows from squaring the pointwise bound on $E$.
The last step follows from Eq.~\eqref{eq:upper_moderate_sum}.

Fix $i$ and let $R:=\sum_{j\ne i}X_j$. If $|R|\le n/3$, the interval from $(R-1)/n$ to $(R+1)/n$ lies in $[-1/2,1/2]$ since $1/3+1/n\le1/2$. On this interval Lemma~\ref{lem:bernstein_markov} bounds $|T_k'|$ by $2k$. The interval has length $2/n$, so the mean value theorem bounds the absolute half-increment by $2k/n$. Elsewhere it is at most one since $|H_{k,n}|\le1$.
We have
\[
 \Pr[|R|>n/3]\le\frac{\E[R^4]}{(n/3)^4}
 \le\frac{3(n-1)^2}{(n/3)^4}\le\frac{3n^2}{(n/3)^4}=\frac{243}{n^2}.
\]
The first step follows from Markov's inequality for $R^4$.
The second step follows from the fourth moment bound for $n-1$ signs.
The third step follows from $(n-1)^2\le n^2$.
The last step follows from $3\cdot3^4=243$.

We have
\[
 \operatorname{Inf}_i(H_{k,n})
 \le(2k/n)^2+\Pr[|R|>n/3]
 \le\frac{4k^2+243}{n^2}\le\frac{247k^2}{n^2}.
\]
The first step follows from averaging the squared half-increment on the two events. The contribution from $|R|\le n/3$ is at most $(2k/n)^2$, and the complement contributes at most its probability.
The second step follows from the tail estimate for $R$.
The last step follows from $243\le243k^2$. This proves Eq.~\eqref{eq:upper_symmetric_estimates}.

Choose the largest odd $k\le d$, so $k\ge d/2$, and let $n:=\lfloor k^2/(128v)\rfloor$. Since $v\le1/8192$, the number inside the floor is at least the integer $64k^2$. Also $n\ge k^2/(256v)$ since $\lfloor t\rfloor\ge t/2$ for $t\ge1$. The variance bound in Eq.~\eqref{eq:upper_symmetric_estimates} gives $V_{k,n}:=\Var[H_{k,n}]\ge v$ because $n\le k^2/(128v)$. Thus $f:=\sqrt{v/V_{k,n}}H_{k,n}$ is symmetric, bounded by one, and of degree at most $d$, with variance $(v/V_{k,n})V_{k,n}=v$.
We have
\[
 \begin{aligned}
 \operatorname{Inf}_i(f)
 &=\frac{v}{V_{k,n}}\operatorname{Inf}_i(H_{k,n})
 \le\operatorname{Inf}_i(H_{k,n})
 \le\frac{247k^2}{n^2}\\
 &\le247k^2(\frac{256v}{k^2})^2
 =247\cdot256^2\frac{v^2}{k^2}
 \le4\cdot247\cdot256^2\frac{v^2}{d^2}.
 \end{aligned}
\]
The first step follows from quadratic scaling of the influence.
The second step follows from $V_{k,n}\ge v$.
The third step follows from the influence bound in Eq.~\eqref{eq:upper_symmetric_estimates}.
The fourth step follows from $n\ge k^2/(256v)$.
The fifth step follows from simple algebra.
The last step follows from $k\ge d/2$. The bound holds for every $i$, proving the assertion.
\end{proof}

\subsection{Estimates for the upper bound}
\label{sec:upper_auxiliary_estimates}

\begin{definition}[Integrated polynomial]\label{def:upper_integrated_polynomial}
For odd $k\ge1$ and $t,u\in[-1,1]$, define
\[
 U_k(t):=\frac{\sin^4(k\arcsin t)}{k^4t^4},\qquad
 Z_k:=\int_0^1 U_k(t)\,\d t,\qquad
 P_k(u):=Z_k^{-1}\int_0^u U_k(t)\,\d t,
\]
where $U_k(0):=1$ by continuity.
\end{definition}

\begin{lemma}\label{lem:upper_kernel}
The odd polynomial $P_k$ has degree at most $4(k-1)+1$. For some absolute $B$, it satisfies $0\le P_k'(u)\le Bk(1+k|u|)^{-4}$ and $0\le1-|P_k(u)|\le B(1+k|u|)^{-3}$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:upper_integrated_polynomial}, the integrand $U_k$ is nonnegative and positive near zero, so $Z_k>0$. By Lemma~\ref{lem:upper_chebyshev}, $\sin(k\arcsin t)$ equals $T_k(t)$ up to sign. Dividing this odd polynomial by $t$ gives an even polynomial of degree $k-1$. Taking the fourth power shows that $U_k$ is even of degree at most $4(k-1)$. Integration makes $P_k$ odd and increases the degree by one. Moreover, $P_k'(u)=U_k(u)/Z_k\ge0$ and $P_k(1)=1$, so $|P_k|\le1$.

For $t\ne0$ let $\theta:=\arcsin t$. The denominator $e^{i\theta}-e^{-i\theta}=2it$ is nonzero.
We have
\[
 \frac{\sin(k\theta)}{\sin\theta}
 =\frac{e^{ik\theta}-e^{-ik\theta}}{e^{i\theta}-e^{-i\theta}}
 =\sum_{j=0}^{k-1}e^{i(k-1-2j)\theta}.
\]
The first step follows from Euler's formula for the sine.
The last step follows from the difference of $k$th powers, with bases $e^{i\theta}$ and $e^{-i\theta}$.

Each of the $k$ summands has modulus one, so $|\sin(k\theta)|\le k|t|$. The bound $|\sin(k\theta)|\le1$ also holds. Thus $U_k(t)\le\min\{1,(k|t|)^{-4}\}$. On $0\le t\le1/(4k)$, the derivative of $\arcsin$ lies between one and two, giving $kt\le k\arcsin t\le2kt\le1/2$. Since $\sin z\ge z/2$ on $[0,1]$, we obtain $U_k(t)\ge1/16$ there. Integrating over this interval gives $Z_k\ge1/(64k)$.
We have
\[
 P_k'(u)=\frac{U_k(u)}{Z_k}
 \le64kU_k(u)
 \le\frac{64k}{\max\{1,k|u|\}^4}
 \le\frac{1024k}{(1+k|u|)^4}.
\]
The first step follows from the fundamental theorem of calculus.
The second step follows from the lower bound on $Z_k$.
The third step follows from the two upper bounds on $U_k$, including $U_k(0)=1$.
The last step follows from $1+k|u|\le2\max\{1,k|u|\}$.

Since $P_k$ is odd and nondecreasing, $|P_k(u)|=P_k(|u|)$.
We have
\[
 1-|P_k(u)|=\int_{|u|}^1 P_k'(t)\,\d t
 \le\int_{|u|}^1\frac{1024k\,\d t}{(1+kt)^4}
 \le\int_{|u|}^\infty\frac{1024k\,\d t}{(1+kt)^4}
 =\frac{1024}{3(1+k|u|)^3}.
\]
The first step follows from integrating $P_k'$ between $|u|$ and $1$.
The second step follows from the derivative estimate.
The third step follows from nonnegativity of the integrand.
The last step follows from the substitution $y:=1+kt$ and the antiderivative $-1/(3y^3)$ of $y^{-4}$. Thus we may take $B:=1024$ for both bounds.
\end{proof}

\begin{lemma}\label{lem:upper_sign_average}
For $n\ge2$ and $N\in\{n-1,n\}$, let $S_N:=\sum_{j=1}^N X_j$ for independent uniform signs $X_j$. For $1\le k\le n$ and $b>1$, we have $\E[(1+k|S_N|/n)^{-b}]\le\sqrt2(1+2/(b-1))\sqrt n/k$.
\end{lemma}
\begin{proof}
For $N=2m$, the binomial probabilities are largest at $S_N=0$, since successive binomial coefficients have ratio $(2m-j)/(j+1)$ at index $j$. Let $p_0:=1$ and $p_m:=4^{-m}\binom{2m}{m}$ for $m\ge1$. Cancelling factorials yields $p_j/p_{j-1}=1-1/(2j)$ for $j\ge1$.
We have
\[
 \log p_m=\sum_{j=1}^m\log(1-1/(2j))
 \le-\frac12\sum_{j=1}^m\frac1j
 \le-\frac12\log(m+1).
\]
The first step follows from multiplying the consecutive ratios.
The second step follows from $\log(1-x)\le-x$ for $0\le x<1$.
The last step follows from $\sum_{j=1}^m1/j\ge\int_1^{m+1}\d t/t$, with the inequality reversed after multiplication by $-1/2$.

For $N=2m+1$, conditioning on the last sign expresses each atom as the average of two atoms of $S_{2m}$, hence at most $p_m$. In either case $m+1\ge n/2$, so every atom has probability at most $\sqrt{2/n}$. Let $\phi(t):=(1+kt/n)^{-b}$ for $t\ge0$.
We have
\[
 \begin{aligned}
 \E[\phi(|S_N|)]
 &\le\sqrt{2/n}\,(1+2\sum_{j\ge1}\phi(j))
 \le\sqrt{2/n}\,(1+2\int_0^\infty\phi(t)\,\d t)\\
 &=\sqrt{2/n}\,(1+\frac{2n}{k(b-1)})
 \le\sqrt2\,(1+\frac2{b-1})\frac{\sqrt n}{k}.
 \end{aligned}
\]
The first step follows from the atom bound, counting zero once and the two possible signs of each positive integer.
The second step follows from monotonicity, since $\phi(j)\le\int_{j-1}^j\phi(t)\,\d t$.
The third step follows from $y:=1+kt/n$, which gives the integral $(n/k)\int_1^\infty y^{-b}\,\d y=n/(k(b-1))$ for $b>1$.
The last step follows from $1\le n/k$, giving $C_b:=\sqrt2(1+2/(b-1))$.
\end{proof}

%% file: 40_lower.tex
\section{Lower bounds for the maximum influence}
\label{sec:lower_bound}

\subsection{Smoothing coordinates up to an increment threshold}
\label{sec:lower_stopped_smoothing}

\begin{theorem}\label{thm:lower_stopped_smoothing}
Let $n,d\ge1$, let $f:Q_n\to[-1,1]$ have degree at most $d$, and let $\mu$ be any product measure on $Q_n$. Let $V:=\Var_\mu[f]$. With the influences from Definition~\ref{def:product_increments}, we have
\[
 \max_{i\in[n]}I_i^\mu(f)\ge
 \frac{1}{192\sqrt{2}e\pi^4}\frac{V^{5/2}}{d^5}.
\]
\end{theorem}
\begin{proof}
Let $M:=\max_i I_i^\mu(f)$. If $V=0$, the conclusion follows from nonnegativity of squared influences. Suppose $V>0$ and set $K:=\pi^2d^2$ and $a:=(V/2)^{3/2}/(6K^2)$. Both parameters are positive. Apply Lemma~\ref{lem:lower_stopped_smoothing} at threshold $a$ and let $g$ be the resulting noise average. Since $g$ is bounded by one and has degree at most $d$, Lemma~\ref{lem:lower_degree_rows} supplies a row of cost at most $K$ at every point.
We have
\[
 \Var_\mu[g]^{3/2}
 \le6K^2\max_iL_i^\mu(g)
 \le6K^2 a
 =(V/2)^{3/2}.
\]
The first step follows from Lemma~\ref{lem:lower_product_third_moment} applied to these rows.
The second step follows from the increment bound in Lemma~\ref{lem:lower_stopped_smoothing}.
The last step follows from the choice of $a$.

Raising both sides to the power $2/3$ gives $\Var_\mu[g]\le V/2$.
We have
\[
 V/2\le V-\Var_\mu[g]\le 8edM/a.
\]
The first step follows from subtracting the variance bound from $V$.
The last step follows from the bound on variance loss in Lemma~\ref{lem:lower_stopped_smoothing}.

We have
\[
 M\ge\frac{Va}{16ed}
 =\frac{V(V/2)^{3/2}}{96edK^2}
 =\frac{V^{5/2}}{192\sqrt2\,edK^2}
 =\frac{V^{5/2}}{192\sqrt2\,e\pi^4d^5}.
\]
The first step follows from multiplying $V/2\le8edM/a$ by $a/(8ed)>0$.
The second step follows from substituting $a=(V/2)^{3/2}/(6K^2)$.
The third step follows from simple algebra, using $2^{3/2}=2\sqrt2$.
The last step follows from $K^2=\pi^4d^4$.

Under the uniform measure $p_iq_i=1/4$. For either value of $X_i$, the squared change under a flip is $(\Delta_i f)^2$. Thus Definition~\ref{def:product_increments} gives $I_i^\mu(f)=\operatorname{Inf}_i(f)$, proving Theorem~\ref{thm:intro_lower_bound}.
\end{proof}

\subsection{From matching to a third moment}
\label{sec:lower_third_moment}

\begin{lemma}[Product-measure all-pairs inequality]\label{lem:lower_product_all_pairs}
For rows $\lambda^x$ of $g:Q_n\to\{0,1\}$, a product measure $\mu$, and $w\in(0,\infty)^n$, we have $\sum_{g(x)=1,g(y)=0}\mu(x)\mu(y)/s_{xy}(w)\le\sum_i I_i^\mu(g)/w_i$.
\end{lemma}
\begin{proof}
Use the notation of Definitions~\ref{def:weighted_overlap} and~\ref{def:product_measure}. For $g(x)=1$ and $g(y)=0$, Lemma~\ref{lem:certificate_overlap} gives a coordinate $i\in\Delta(x,y)$ with $\lambda_i^x\lambda_i^y>0$. Thus $s_{xy}(w)>0$ even if one of the points has zero probability.

For each subcube $C(F,z)$ in Definition~\ref{def:free_coordinates}, multiply the inequality in Lemma~\ref{lem:subcube_pairs} by the nonnegative weight
\[
 c(F,z):=\prod_{j\in F}p_jq_j\prod_{j\notin F}\mu_j(z_j)^2
\]
and sum over all $F\subseteq[n]$ and $z\in Q_{[n]\setminus F}$. To identify the left side, fix an ordered pair $x,y$ with $g(x)=1$ and $g(y)=0$. In a subcube with free set $F$, the antipode of $x$ is $x^F$, so the equation $y=x^F$ forces $F=\Delta(x,y)$. The fixed coordinates must be $z=x_{[n]\setminus F}$. Conversely, these choices put $x$ and $y$ at opposite vertices of $C(F,z)$. Thus the ordered pair occurs exactly once.
We have
\[
 c(F,z)
 =\prod_{j\in F}\mu_j(x_j)\mu_j(y_j)\prod_{j\notin F}\mu_j(z_j)^2
 =\prod_{j=1}^n \mu_j(x_j)\mu_j(y_j)
 =\mu(x)\mu(y).
\]
The first step follows from $x_j=-y_j$ for $j\in F$, so the two marginal probabilities multiply to $p_jq_j$.
The second step follows from $x_j=y_j=z_j$ for $j\notin F$.
The last step follows from the product structure of $\mu$.

Fix a boundary edge in direction $i$ and let $u\in Q_{[n]\setminus\{i\}}$ record the other coordinates of its endpoints. The subcubes containing it are exactly those with $i\in F$ and $z=u_{[n]\setminus F}$. Their weights sum to $W_i(u):=\sum_{F\ni i}c(F,u_{[n]\setminus F})$.
We have
\[
 W_i(u)=p_iq_i\prod_{j\ne i}(p_jq_j+\mu_j(u_j)^2)
 =p_iq_i\prod_{j\ne i}\mu_j(u_j)
 =p_iq_i\mu_{-i}(u).
\]
The first step follows from expanding the product. For each $j\ne i$, choosing $p_jq_j$ makes $j$ free, and choosing $\mu_j(u_j)^2$ fixes it at $u_j$.
The second step follows from $p_jq_j=\mu_j(u_j)(1-\mu_j(u_j))$.
The last step follows from Definition~\ref{def:product_measure}.

For a Boolean function the edge at $u$ is a boundary edge exactly when $(\Delta_i g(u))^2=1$. Thus these edges have total weight $p_iq_i\E_{\mu_{-i}}[(\Delta_i g)^2]=I_i^\mu(g)$ by Definition~\ref{def:product_increments}. Dividing by $w_i$ and summing over $i$ gives $\sum_i I_i^\mu(g)/w_i$ on the right. Together with the pair weights $\mu(x)\mu(y)$ on the left, this proves the claim.
\end{proof}

\begin{lemma}[Third moment from fractional certificates]\label{lem:lower_product_third_moment}
If $h:Q_n\to\mathbb R$ has a row of cost at most $K$ at every point, then $\Var_\mu[h]^{3/2}\le6K^2\max_i L_i^\mu(h)$ for every product measure $\mu$.
\end{lemma}
\begin{proof}
Fixing deterministic coordinates preserves the variance and remaining increments and cannot increase row costs. We may assume full support and nonconstant $h$, since constants satisfy the claim. Each $x$ has some $y$ with $h(y)\ne h(x)$. Definition~\ref{def:certificate_row} at $S:=\Delta(x,y)$ then gives $|a^x|_1>0$ for every row, so $K>0$.

Choose rows $a^x$ of cost at most $K$ and let $s_{xy}(w)$ be their overlap from Definition~\ref{def:weighted_overlap}. For $t\notin h(Q_n)$, Lemma~\ref{lem:threshold_rows} gives rows $a^x/|h(x)-t|$ of the threshold function $g_t$ in Definition~\ref{def:threshold_function}. For $h(y)<t<h(x)$, their overlap is $s_{xy}(w)/((h(x)-t)(t-h(y)))$ by Lemma~\ref{lem:threshold_overlap}. In particular, $s_{xy}(w)>0$ whenever $h(x)>h(y)$.

In Lemma~\ref{lem:lower_product_all_pairs} for $g_t$, an ordered pair contributes exactly when $g_t(x)=1$ and $g_t(y)=0$. Outside the finite set $h(Q_n)$ this is equivalent to $h(y)<t<h(x)$. The positive parts extend the contribution by zero outside this interval. We may integrate term by term since the sums are finite and the excluded levels have measure zero.
We have
\begin{equation}\label{eq:lower_product_integrated_pairs}
 \begin{aligned}[b]
 \sum_{h(y)<h(x)}\frac{\mu(x)\mu(y)(h(x)-h(y))^3}{6s_{xy}(w)}
 &=\sum_{h(y)<h(x)}\frac{\mu(x)\mu(y)}{s_{xy}(w)}
   \int_{\mathbb R}(h(x)-t)_+(t-h(y))_+\,\d t\\
 &\le\sum_i\frac1{w_i}\int_{\mathbb R}I_i^\mu(g_t)\,\d t
 =\frac14\sum_i\frac{L_i^\mu(h)}{w_i}.
 \end{aligned}
\end{equation}
The first step follows from Lemma~\ref{lem:level_integrals} with $u:=h(x)$ and $v:=h(y)$.
The second step follows from integrating Lemma~\ref{lem:lower_product_all_pairs} with the reciprocal overlap of the threshold rows.
The last step follows from Lemma~\ref{lem:integrated_influence} for each coordinate.

Let $M_1:=\max_iL_i^\mu(h)$. Fix $r\in\mathbb R$ and set $A:=\{h>r\}$ and $B:=\{h\le r\}$. Suppose both sets are nonempty. In Definition~\ref{def:pair_weights}, take
\[
 J(x,y):=\Delta(x,y),\qquad
 \lambda^x:=\frac{a^x}{\mu(x)(h(x)-r)^3},\qquad
 \nu^y:=\frac{a^y}{\mu(y)}.
\]
All denominators are positive by full support and $h(x)>r$ for $x\in A$. Pulling the two scaling factors out of the sum gives $D_{xy}(w)=s_{xy}(w)/(\mu(x)\mu(y)(h(x)-r)^3)>0$. For $h(x)>h(y)$ let $c_{xy}:=\mu(x)\mu(y)/s_{xy}(w)$.
We have
\[
 \begin{aligned}
 \sum_{(x,y)\in A\times B}\frac1{D_{xy}(w)}
 &=\sum_{(x,y)\in A\times B}c_{xy}(h(x)-r)^3
 \le\sum_{(x,y)\in A\times B}c_{xy}(h(x)-h(y))^3\\
 &\le\sum_{h(x)>h(y)}c_{xy}(h(x)-h(y))^3
 \le\frac32\sum_i\frac{L_i^\mu(h)}{w_i}
 \le\frac32M_1\sum_i\frac1{w_i}.
 \end{aligned}
\]
The first step follows from the formula for $D_{xy}(w)$.
The second step follows from $0<h(x)-r\le h(x)-h(y)$ on $A\times B$.
The third step follows from adding nonnegative summands.
The fourth step follows from multiplying Eq.~\eqref{eq:lower_product_integrated_pairs} by six, giving $6/4=3/2$.
The last step follows from $L_i^\mu(h)\le M_1$ and $w_i>0$.

This holds for every positive $w$, as required by Lemma~\ref{lem:remove_weights}. Define $P:=\sum_{x\in A}1/|\lambda^x|_1$ and $Q:=\sum_{y\in B}1/|\nu^y|_1$.
We have
\[
 P=\sum_{x\in A}\frac{\mu(x)(h(x)-r)^3}{|a^x|_1}
 \ge\frac{\E_\mu[(h-r)_+^3]}K,\qquad
 Q=\sum_{y\in B}\frac{\mu(y)}{|a^y|_1}
 \ge\frac{\Pr_\mu[h\le r]}K.
\]
In the first equation, the first step follows from the scaling of $\lambda^x$. The last step follows from $|a^x|_1\le K$, since $(h-r)_+$ vanishes off $A$.
In the second equation, the first step follows from the scaling of $\nu^y$. The last step follows from $|a^y|_1\le K$, since the mass of $B$ is $\Pr_\mu[h\le r]$.

We have
\[
 \E_\mu[(h-r)_+^3]\Pr_\mu[h\le r]\le K^2PQ\le\tfrac32K^2M_1.
\]
The first step follows from multiplying the two nonnegative lower bounds on $P$ and $Q$.
The last step follows from Lemma~\ref{lem:remove_weights} with $C:=3M_1/2$.

If $A$ is empty, $(h-r)_+$ vanishes everywhere. If $B$ is empty, $\Pr_\mu[h\le r]=0$. Thus the bound holds for all $r$. Replacing $h$ by $-h$ preserves each absolute difference in Definition~\ref{def:certificate_row}, so the same rows work. It also preserves every $L_i^\mu$ and hence $M_1$. Applying the bound to $-h$ at $-r$ gives $\E_\mu[(r-h)_+^3]\Pr_\mu[h\ge r]\le\tfrac32K^2M_1$.

Choose a median $r$ of $h$. By definition, $\Pr_\mu[h\le r]\ge1/2$ and $\Pr_\mu[h\ge r]\ge1/2$, including when $h$ has an atom at $r$. Dividing each one-sided estimate by its probability bounds each third moment by $3K^2M_1$.
We have
\[
 \begin{aligned}
 \Var_\mu[h]^{3/2}
 &\le(\E_\mu[(h-r)^2])^{3/2}
 \le\E_\mu[|h-r|^3]\\
 &=\E_\mu[(h-r)_+^3]+\E_\mu[(r-h)_+^3]
 \le6K^2M_1.
 \end{aligned}
\]
The first step follows from $\E_\mu[(h-r)^2]=\Var_\mu[h]+(\E_\mu[h]-r)^2$.
The second step follows from Jensen's inequality for the convex function $u\mapsto u^{3/2}$ on $[0,\infty)$.
The third step follows from $|u|^3=u_+^3+(-u)_+^3$.
The last step follows from adding the two one-sided bounds.
\end{proof}

\subsection{The cost of smoothing active coordinates}
\label{sec:lower_smoothing_cost}

For $f,\mu,V$ as in Theorem~\ref{thm:lower_stopped_smoothing}, let $M:=\max_i I_i^\mu(f)$. The following lemma controls the variance lost when we reduce the mean absolute increments to a prescribed threshold.

\begin{lemma}\label{lem:lower_stopped_smoothing}
For every $a>0$, some $g:=T_r f$ of degree at most $d$ and range in $[-1,1]$ satisfies $\max_i L_i^\mu(g)\le a$ and $0\le V-\Var_\mu[g]\le8edM/a$.
\end{lemma}
\begin{proof}
Fix the coordinates with deterministic marginals at their almost sure values. Their influences and weighted increments vanish because $p_iq_i=0$. The restriction preserves the variance and all remaining influences. On the original cube we set the deterministic retention probabilities to zero, so the final noise average uses precisely these fixed values. If all marginals are deterministic, this gives a constant function and $V=0$. We may therefore assume that the remaining marginals have full support.

Let $F$ be the multilinear extension of $f$. For the noise operator in Definition~\ref{def:coordinate_noise}, Lemma~\ref{lem:noise_derivative} gives $(T_r f)(x)=F(z)$ with $z_i:=m_i+r_i(x_i-m_i)$. This affine substitution preserves the degree upper bound $d$. The range lies in $[-1,1]$ because $T_r f$ is an average of values of $f$.

Let $s$ decrease from $1$ to $0$, starting at $r_i(1):=1$ for every $i$. Let $g_s:=T_{r(s)}f$. Freeze immediately every coordinate with $L_i^\mu(f)\le a$. Each remaining coordinate is active and follows $r_i(s):=s$ until $L_i^\mu(g_s)$ first reaches $a$. At that time freeze its retention probability at its current value. Freeze all ties together. Let $A_s$ be the set of active coordinates between consecutive freezing times.

The increments are continuous functions of the retention probabilities since the expectation is a finite sum. For an active coordinate, Lemma~\ref{lem:noise_contraction} bounds its increment by $sL_i^\mu(f)$. This is at most $2s$ since $|\Delta_i f|\le2$ and $4p_iq_i\le1$. Thus every active increment reaches $a>0$ before $s=0$. Each freezing time removes at least one coordinate, so there are at most $n$ such times. By the monotonicity in Lemma~\ref{lem:noise_contraction}, a frozen coordinate stays at or below $a$. Hence $\max_i L_i^\mu(g_0)\le a$.

Fix $0<s<1$ between freezing times and evaluate $z$ at $x=X$ and $r=r(s)$. For $i\in A_s$, we have $z_i=(1-s)m_i+sX_i$.
We have
\[
 1-z_i^2\ge(1-s)(1-m_i^2)+s(1-X_i^2)
 =(1-s)(1-m_i^2)=(1-s)\sigma_i^2.
\]
The first step follows from concavity of $u\mapsto1-u^2$.
The second step follows from $X_i^2=1$.
The last step follows from $1-(2p_i-1)^2=4p_iq_i$ in Definition~\ref{def:product_measure}.

Since $0\le\sigma_i\le1$, its square is at most $\sigma_i$. Taking square roots in the preceding bound thus gives $\sigma_i^2\le\sqrt{1-z_i^2}/\sqrt{1-s}$. Lemma~\ref{lem:multilinear_extension} ensures that $|F|\le1$ on the solid cube.
We have
\begin{equation}\label{eq:lower_active_coordinates}
 \begin{aligned}[b]
 a|A_s|&\le\sum_{i\in A_s}L_i^\mu(g_s)
 =\E_\mu[\sum_{i\in A_s}\sigma_i^2|\Delta_i g_s|]\\
 &=2s\E_\mu[\sum_{i\in A_s}\sigma_i^2|\partial_i F(z)|]
 \le\frac{2s}{\sqrt{1-s}}\E_\mu[\sum_{i\in A_s}\sqrt{1-z_i^2}|\partial_i F(z)|]\\
 &\le\frac{2s}{\sqrt{1-s}}\E_\mu[\sum_{i=1}^n\sqrt{1-z_i^2}|\partial_i F(z)|]
 \le\frac{2eds}{\sqrt{1-s}}.
 \end{aligned}
\end{equation}
The first step follows from $L_i^\mu(g_s)>a$ for every active coordinate.
The second step follows from Definition~\ref{def:product_increments}, since $\sigma_i^2=4p_iq_i$ and $\Delta_i g_s$ depends only on $X_{-i}$.
The third step follows from Lemma~\ref{lem:noise_derivative} with $r_i(s)=s$.
The fourth step follows from the upper bound on $\sigma_i^2$ for active coordinates.
The fifth step follows from adding nonnegative terms.
The last step follows from Lemma~\ref{lem:lower_weighted_gradient} at each $z$.

Let $W(s):=\Var_\mu[g_s]$. On each open interval between freezing times, $A_s$ is fixed and only the active retention probabilities vary. By Lemma~\ref{lem:noise_contraction}, each $I_i^\mu(g_s)$ is at most $I_i^\mu(f)$ and hence at most $M$.
We have
\[
 W'(s)=\frac2s\sum_{i\in A_s}I_i^\mu(g_s)
 \le\frac{2M}{s}|A_s|
 \le\frac{2M}{s}\frac{2eds}{a\sqrt{1-s}}
 =\frac{4edM}{a\sqrt{1-s}}.
\]
The first step follows from Lemma~\ref{lem:noise_variance_derivative}.
The second step follows from bounding each of the $|A_s|$ summands by $M$.
The third step follows from Eq.~\eqref{eq:lower_active_coordinates} after division by $a>0$.
The last step follows from simple algebra.

The derivative is nonnegative by its formula as a sum of influences. The retention probabilities are continuous and piecewise affine, so $W$ is continuous and piecewise polynomial. The contributions of shared endpoints cancel when we add the variance changes over the intervals. Since $g_1=f$, we have $W(1)=V$.
We have
\[
 V-\Var_\mu[g_0]=\int_0^1 W'(s)\,\d s
 \le\frac{4edM}{a}\int_0^1\frac{\d s}{\sqrt{1-s}}
 =\frac{8edM}{a}.
\]
The first step follows from the fundamental theorem of calculus on each interval.
The second step follows from integrating the upper bound on $W'(s)$.
The last step follows from the antiderivative $-2\sqrt{1-s}$, whose endpoint difference is two. Thus $g:=g_0$ has the required increments and $0\le V-\Var_\mu[g]\le8edM/a$.
\end{proof}

\begin{lemma}[Contraction under noise]\label{lem:noise_contraction}
For $h:Q_n\to\mathbb R$ and $r\in[0,1]^n$, we have $L_i^\mu(T_rh)\le r_i L_i^\mu(h)$ and $I_i^\mu(T_rh)\le r_i^2 I_i^\mu(h)$. Both quantities on the left are nondecreasing in each $r_j$.
\end{lemma}
\begin{proof}
Sample $X\sim\mu$ and generate $Y$ from $X$ as in Definition~\ref{def:coordinate_noise}. The coordinates of $Y$ are independent with laws $\mu_i$, since each coordinate is either kept or resampled from its own marginal. When we evaluate $T_r h$ at inputs with $x_i=1$ and $x_i=-1$ and subtract, the resampled branch in direction $i$ cancels. The retained branch has probability $r_i$. Consequently $\Delta_i(T_rh)=r_i\E[\Delta_i h(Y_{-i})\mid X_{-i}]$.

Let $D:=\Delta_i h(Y_{-i})$, where the expectation below is over both $X$ and the noise. Take $b\in\{1,2\}$.
We have
\[
 \begin{aligned}
 \E_{\mu_{-i}}|\Delta_i(T_rh)|^b
 &=r_i^b\E[|\E[D\mid X_{-i}]|^b]
 \le r_i^b\E[\E[|D|^b\mid X_{-i}]]\\
 &=r_i^b\E[|D|^b]
 =r_i^b\E_{\mu_{-i}}|\Delta_i h|^b.
 \end{aligned}
\]
The first step follows from the increment formula and $r_i\ge0$.
The second step follows from conditional Jensen's inequality for $u\mapsto|u|^b$.
The third step follows from the tower property of conditional expectation.
The last step follows from $Y_{-i}\sim\mu_{-i}$.

For $b=1$ multiply by $4p_iq_i$, and for $b=2$ multiply by $p_iq_i$. Definition~\ref{def:product_increments} gives the two asserted bounds. If $0\le r'_j\le r_j$ for all $j$, take $t_j:=r'_j/r_j$ when $r_j>0$ and $t_j:=0$ otherwise. In two successive noise averages the original sign survives both retention decisions with probability $r_jt_j=r'_j$. Otherwise the final sign is drawn from $\mu_j$. Hence $T_{r'}h=T_t(T_rh)$. Applying the bounds just proved to $T_rh$ and using $t_i\le1$ proves monotonicity.
\end{proof}

Assume that $\mu$ has full support. On an open interval in $(0,1)$ fix a set $A\subseteq[n]$. Let $r_i(s):=s$ for $i\in A$ and let every other retention probability be constant. Set $g_s:=T_{r(s)}f$.

\begin{lemma}[Variance along the noise path]\label{lem:noise_variance_derivative}
On this interval, $\frac{\d}{\d s}\Var_\mu[g_s]=\frac2s\sum_{i\in A}I_i^\mu(g_s)$.
\end{lemma}
\begin{proof}
Let $\chi_i(x):=(x_i-m_i)/\sigma_i$, $\chi_S^\mu(x):=\prod_{i\in S}\chi_i(x)$ and $\widehat h_\mu(S):=\E_\mu[h\chi_S^\mu]$. Full support ensures $\sigma_i>0$. Each $\chi_i$ has mean zero and second moment one by Definition~\ref{def:product_measure}. For distinct sets $S,T$, any coordinate in their symmetric difference contributes a mean-zero factor to $\E_\mu[\chi_S^\mu\chi_T^\mu]$. Independence therefore makes the $2^n$ functions orthonormal. They form a basis since the space of functions on $Q_n$ has dimension $2^n$.

Averaging over coordinate $i$ kills $\chi_S^\mu$ if $i\in S$ and fixes it otherwise. At fixed $X_{-i}$, let $h_+:=h(X_{-i},1)$ and $h_-:=h(X_{-i},-1)$. Their deviations from $p_ih_++q_ih_-$ are $q_i\Delta_i h$ and $-p_i\Delta_i h$, respectively. Thus the conditional variance is $(p_iq_i^2+q_ip_i^2)(\Delta_i h)^2=p_iq_i(\Delta_i h)^2$.
We have
\[
 \Var_\mu[h]=\sum_{S\ne\emptyset}\widehat h_\mu(S)^2,\qquad
 I_i^\mu(h)=\E_\mu[(h-\E_\mu[h\mid X_{-i}])^2]=\sum_{S\ni i}\widehat h_\mu(S)^2.
\]
The first equation follows from Parseval's identity after removing the constant term $\widehat h_\mu(\emptyset)=\E_\mu[h]$.
In the second equation, the first step follows from the conditional variance calculation and Definition~\ref{def:product_increments}.
The last step follows from Parseval's identity since subtracting the conditional mean leaves precisely the terms with $i\in S$.

Resampling a sign of mean $m_i$ annihilates its centered factor $\chi_i$ in expectation. Thus noise multiplies each basis term by the product of retention probabilities on its support. Let $\widehat g_{s,\mu}(S)$ be the coefficient of $g_s$ on $S$. Then $\widehat g_{s,\mu}(S)=\widehat f_\mu(S)\prod_{j\in S}r_j(s)$, a constant times $s^{|S\cap A|}$ on this interval.
We have
\[
 \begin{aligned}
 \frac{\d}{\d s}\Var_\mu[g_s]
 &=\sum_{S\ne\emptyset}\frac{\d}{\d s}\widehat g_{s,\mu}(S)^2
 =\frac{2}{s}\sum_{S\ne\emptyset}|S\cap A|\widehat g_{s,\mu}(S)^2\\
 &=\frac{2}{s}\sum_{i\in A}\sum_{S\ni i}\widehat g_{s,\mu}(S)^2
 =\frac{2}{s}\sum_{i\in A}I_i^\mu(g_s).
 \end{aligned}
\]
The first step follows from differentiating the finite variance expansion term by term.
The second step follows from the power rule for $s^{2|S\cap A|}$, including the constant case when $S\cap A=\emptyset$.
The third step follows from counting each set $S$ once for every $i\in S\cap A$.
The last step follows from the influence expansion for $h:=g_s$.
\end{proof}